\documentclass[11pt]{amsart}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{float}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\title{A Matching Certificate for Varela}
\author{Frank Vega}
\address{Information Physics Institute, 840 W 67th St, Hialeah, FL 33012, USA}
\email{vega.frank@gmail.com}
\date{December 18, 2026}
\begin{document}
\begin{abstract}
Varela~0.3.8 compares the improved bipartite-layer cover with a pruned maximal-matching cover. Let $r$ count components containing an edge, and let $z$ count those in which pruning removes no matching endpoint. We prove that the output $C$ satisfies $|C|+r+z\le2\tau(G)$ and that the matching $M$ yields the lower bound $|M|+z\le\tau(G)$. We classify the connected triangle-free graphs on which the component bound certifies a factor of $\sqrt{2}$ and give a triangle-free family with NP-hard exact Vertex Cover on which the bound yields a factor of $5/4$.
\end{abstract}
\maketitle

\section{Introduction}
Let $G=(V,E)$ be a finite simple undirected graph with $n=|V|$ vertices and $m=|E|$ edges. A set $C\subseteq V$ is a \emph{vertex cover} when every edge has an endpoint in $C$, and $\tau(G)$ denotes the minimum size of a vertex cover. Computing $\tau(G)$ is NP-hard~\cite{Karp1972}, and approximating it within any constant factor smaller than $2$ is hard under the Unique Games Conjecture~\cite{KhotRegev2008}.

Varela~0.3.8~\cite{Varela2026} retains the c9 pipeline and three improvers from version~0.3.7. It adds a final comparison with a pruned maximal-matching cover and can report the resulting certificate. All bounds refer to the graph after removing self-loops and isolated vertices.

\section{The algorithm}\label{sec:algorithm}
Algorithm~\ref{alg:varela} uses Salvador's bipartite-layer strategy c9 and its three improvers~\cite{Salvador2026}. The bipartite solver starts from a greedy maximal matching, performs bounded Hopcroft--Karp phases~\cite{HopcroftKarp1973}, and constructs covers from alternating reachability. Each improver accepts a proposal when it is a valid cover no larger than its input. The two steps after the final c9 pruning add Salvador's maximal-matching candidate c2 and compare it with the improved cover.

\begin{algorithm}[htbp]
\caption{Varela 0.3.8}\label{alg:varela}
\begin{algorithmic}[1]
\Require Simple undirected graph $G=(V,E)$ without isolated vertices or self-loops
\Ensure Vertex cover $C\subseteq V$
\State $C_0 \gets \emptyset$
\For{each connected component $K$ of $G$}
  \If{$K$ is bipartite}
    \State $C_0 \gets C_0 \cup \mathrm{BipartiteCover}(K)$
    \Statex \hspace{\algorithmicindent}\textit{// matching + bounded HK phases + K\H{o}nig}
  \Else
    \State Build bipartite edge layers $L_0,\dots,L_{t-1}$ of $K$ by majority 2-colouring
    \State Try up to $O(1)$ orders $\pi$ of the layers; for each order, solve layers
    \Statex \hspace{\algorithmicindent}with vertices already selected discarded; keep the smallest cover of $K$
    \State $C_0 \gets C_0 \cup$ (best layer-order cover of $K$)
  \EndIf
\EndFor
\State $C_0 \gets \mathrm{Prune}(G, C_0)$
\Statex \hspace{\algorithmicindent}\textit{// drop vertices whose neighbours all lie in the cover}
\State $C \gets \mathrm{LocalSearch}(G, C_0)$ \Comment{budgeted $(1,2)$-swaps}
\State $C \gets \mathrm{ReduceSearch}(G, C)$ \Comment{swaps + exact reductions / folds}
\State $C \gets \mathrm{ConsensusForce}(G, C)$
\Statex \hspace{\algorithmicindent}\textit{// force vertices agreed by the pool; re-solve residual}
\State $C \gets \mathrm{Prune}(G,C)$
\State $M \gets$ a greedy maximal matching of $G$
\State $B \gets \mathrm{Prune}(G,V(M))$ \Comment{$V(M)$ is the set of endpoints}
\State \Return the smaller of $C$ and $B$, retaining $C$ on ties
\end{algorithmic}
\end{algorithm}

\section{Correctness and approximation ratio}\label{sec:ratio}
\begin{theorem}\label{thm:general}
Let $B$ be the pruned endpoint cover of the maximal matching $M$ used in the final comparison. Let $r$ count the connected components with an edge, and $z$ count those in which $B$ retains every matching endpoint. The returned cover $C$ is minimal, and
\[
 |M|+z\le \tau(G), \qquad |C|+r+z\le 2\tau(G).
\]
Its complement is a maximal independent set.
\end{theorem}
\begin{proof}
The c9 cover meets each edge in the layer where it is processed or at a vertex selected earlier, and the improvers accept only valid covers no larger than their input. The maximal-matching endpoints cover every edge since an edge disjoint from those endpoints would extend the matching. Pruning removes a vertex only when its neighbours are already in the cover, so it preserves validity. Every retained vertex has a neighbour outside the cover when visited, and that neighbour stays outside. Thus each of the final candidates ($C$ and $B$) is a minimal cover and its complement is maximal independent.

Fix an edge-containing component $K$. Write $m_K=|M\cap E(K)|$, $b_K=|B\cap V(K)|$, and let $z_K$ be one if $b_K=2m_K$ and zero otherwise. Every cover meets the matching, so $\tau(K)\ge m_K$. If $\tau(K)=m_K$, any optimum uses exactly one endpoint of each matching edge and contains no vertices outside the endpoint set. An endpoint omitted by the optimum has all its neighbours in the optimum. Pruning therefore removes a vertex in $K$: if every endpoint were retained, the omitted one could have been removed when visited. Thus $z_K=1$ implies $\tau(K)\ge m_K+1$.

In all cases $\tau(K)\ge m_K+z_K$ and $b_K\le 2m_K-1+z_K$, so $b_K+1+z_K\le 2\tau(K)$. Sum over the edge-containing components and use $|C|\le |B|$.
\end{proof}

The quantity $|M|+z$ is an input-specific lower certificate. For example, on a disjoint union of $q$ triangles the matching has $q$ edges and pruning removes no endpoints. The certificate gives $\tau(G)\ge2q$, which matches the returned cover. The matching count alone gives only $\tau(G)\ge q$.

When $\tau(G)>0$, the component bound gives the factor $2-(r+z)/\tau(G)$, so the factor is at most $1.999999999$ whenever $\tau(G)\le 10^9(r+z)$. A separate check using only observed sizes certifies that factor whenever $10^9|C|\le1999999999(|M|+z)$.

The Python call \texttt{find\_vertex\_cover(graph, info=info)} returns $C$ and writes the certificate to the supplied dictionary. It reports the matching size $|M|$, the pruned matching-cover size $|B|$, the counts $r$ and $z$, the lower bound $|M|+z$, and the Boolean result of the integer ratio check above. Edgeless inputs report zero counts and pass the integer check.

We ran Varela 0.3.8 on the $1245$ graphs with an edge in NetworkX's \texttt{graph\_atlas\_g} and checked both inequalities against exact optima. The lower certificate $|M|+z$ strictly improved on $|M|$ for $148$ graphs, reaching the optimum on $64$ of those.

\section{Triangle-free graphs}\label{sec:triangle-free}

An edgeless connected graph has optimum zero and Varela returns the empty cover. On a connected graph with an edge, $r=1$. Write $S$ for the endpoints of the maximal matching $M$. The certificate bit $z$ is one exactly when $S$ is already a minimal cover. Indeed, pruning only deletes vertices and finishes with a minimal cover. The inequality $(2-\sqrt{2})\tau(G)\le 1+z$ suffices for the component bound to certify $|C|\le\sqrt{2}\,\tau(G)$.

\begin{theorem}\label{thm:triangle-free-classification}
Let $G$ be connected and triangle-free with at least one edge, and fix the maximal matching $M$. Then $(2-\sqrt{2})\tau(G)\le 1+z$ holds exactly in the following cases.
\begin{enumerate}
\item $G$ is a star, including a single edge.
\item $G$ is a double star with a leaf at each of its two centres, and $M$ consists of the edge joining the centres.
\item $M$ has two edges, $S$ is a minimal cover, and two distinct nonadjacent vertices of $S$ have the same singleton neighbourhood outside $S$.
\end{enumerate}
\end{theorem}
\begin{proof}
Since $4/3\le\sqrt{2}<3/2$ and $\tau(G)$ is an integer, the numerical condition is equivalent to $\tau(G)\le1$ when $z=0$ and to $\tau(G)\le3$ when $z=1$. In the first case, a one-vertex cover contains the centre of a star: every other vertex must be adjacent to it by connectivity.

For $z=1$, Theorem~\ref{thm:general} gives $1\le |M|\le\tau(G)-1\le2$. If $M=\{ab\}$, then $\{a,b\}$ is a minimal cover, so each centre has a neighbour outside $\{a,b\}$. Every outside vertex is adjacent to at least one centre by connectivity and to at most one by triangle-freeness. This gives case~2. If $|M|=2$, then $\tau(G)=3$ and $|S|=4$. A minimum cover intersects $S$ in at least two vertices to meet the matching, and it cannot lie inside $S$ because $S$ is minimal. It therefore contains two vertices of $S$ and one vertex $w$ outside $S$. The omitted endpoints are nonadjacent. Each has an outside neighbour by minimality of $S$, and all its outside neighbours must equal $w$.

Conversely, a star has a cover of size one. In case~2 the centre pair is a minimal cover of size two. In case~3, removing the two given endpoints from $S$ and adding their common outside neighbour produces a cover of size three. The size and the bit $z$ in each case give the required numerical condition.
\end{proof}

\begin{theorem}\label{thm:padded-hardness}
There is a polynomial-time transformation from arbitrary Vertex Cover instances to a family of triangle-free graphs on which exact Vertex Cover is NP-hard and Varela 0.3.8 has approximation factor at most $5/4$.
\end{theorem}
\begin{proof}
Given a graph $F$ with $m$ edges, form $H$ by replacing each edge $uv$ by a path $u,a_{uv},b_{uv},v$ with private internal vertices. This graph is triangle-free. Fix a set $S$ of original vertices. For each path, covering it requires at least one internal vertex for the middle edge, and requires both internal vertices if neither original endpoint lies in $S$. These requirements are sufficient: if an original endpoint is missing, choose the internal vertex next to it, and if both original endpoints are in $S$, choose either internal vertex. Thus a cover of $F$ extends to one of $H$ with $m$ additional vertices. Conversely, from a cover of $H$ keep its original vertices, and add one endpoint of each original edge missed by them. Each such edge has already incurred a second internal vertex in the cover of $H$. Consequently $\tau(H)=m+\tau(F)$.

Let $N=|V(H)|$ and let $G$ be the disjoint union of $H$ with $3N$ independent copies of $K_2$. The padding preserves triangle-freeness and contributes $3N$ to the optimum. The decision reduction sends $(F,k)$ to $(G,k+m+3N)$ and preserves the answer in both directions. The construction has linear size in the vertex and edge lists, so the exact hardness follows from Vertex Cover's NP-completeness~\cite{Karp1972}.

Each padding edge contributes one to $r$. Theorem~\ref{thm:general} and $\tau(H)\le N$ give
\[
 |C|+3N\le 2\tau(G),\qquad
 \tau(G)=\tau(H)+3N\le4N,\qquad
 4|C|\le 5\tau(G).
\]
The last inequality includes the empty input without requiring a ratio with zero denominator.
\end{proof}

The reduction preserves a one-unit difference in optimum values. At the positive padded threshold $k'=k+m+3N$, the separation between $k'$ and $k'+1$ is only the factor $1+1/k'$, which can approach one as the family grows. The complexity conclusion concerns deciding an exact threshold on the padded family. A hardness-of-approximation conclusion would require a reduction with a suitable multiplicative gap. The family-specific $5/4$ guarantee leaves the unrestricted Unique Games barrier intact.

\section{Running time}\label{sec:time}
The added matching computation, pruning pass, and component counts use $O(n+m)$ operations with constant-time adjacency lookups and updates. Varela 0.3.7 uses comparison sorting for degree-ordered pruning. Under the fixed-budget analysis of c9 and its improvers, the combined implementation has an $O(m+n\log(n+1))$ operation bound including those sorts.

\section{Lean formalization}\label{sec:lean}
The Lean reference solver implements the two-candidate comparison in Algorithm~\ref{alg:varela}. Its theorem \texttt{referenceVarela\_component\_certificate} proves both inequalities of Theorem~\ref{thm:general} against every vertex cover $D$. The executable certificate takes component labels as input. Lean also proves the bounds for any supplied partition whose labels agree across every edge. Python computes the connected components internally. The reference and Python implementations can choose different maximal matchings and pruning orders.

The module \texttt{Abrazo.TriangleFreeCases} verifies both directions of Theorem~\ref{thm:triangle-free-classification} using the pruning test for $z$. The module \texttt{Abrazo.PaddedHardness} verifies triangle-freeness, the output vertex count, both directions of the exact-threshold equivalence, and the $5/4$ bound for the reference solver. The proof of Theorem~\ref{thm:padded-hardness} supplies the construction time and invokes the classical NP-completeness of Vertex Cover.

The Challenge and Solution also contain two separate statements about Unique Games.
\begin{itemize}
\item \texttt{ugc\_implies\_np\_subexp} composes the hardness reduction with a subexponential Unique Games solver (Proposition~\ref{prop:subexp}); the size hypothesis, the hardness implication and the existence of the solver are premises.
\item \texttt{ugc\_implies\_sparse\_3sat\_subexp} derives the conclusion of Proposition~\ref{prop:eth} from that of Proposition~\ref{prop:subexp}.
\end{itemize}
The module \texttt{Abrazo.Hardness} also contains the following statements on the Lean reference implementation of Varela.
\begin{itemize}
\item \texttt{varelaAlgorithm\_minimal}: the output is a minimal vertex cover.
\item \texttt{varelaAlgorithm\_bound}: $|C|+r\le2|D|$ for every vertex cover $D$, with $r$ the number of connected components containing an edge (Theorem~\ref{thm:general}).
\item \texttt{varela\_above\_threshold\_on\_images}: on the images of a reduction, the output exceeds the threshold whenever every cover of the image does (Proposition~\ref{prop:varelaimage}).
\end{itemize}

\appendix
\section{State of the art}\label{sec:soa}
\begin{itemize}
\item The size-blowup hypothesis of Section~\ref{sec:subexp} is not established. Arora, Barak and Steurer state that their results stop short of refuting the Unique Games Conjecture and only suggest that Unique Games is easier than NP-hard problems such as 3-SAT~\cite{AroraBarakSteurer2015}. Steurer's thesis states that hardness results based on the Unique Games Conjecture do not rule out subexponential algorithms~\cite{Steurer2010}.
\item Vertex cover is not known to be equivalent to Unique Games. If it were, the algorithm of Arora, Barak and Steurer would extend to it~\cite{ManurangsiTrevisan2018}.
\item The best subexponential-type results for vertex cover are mildly exponential. Bansal et al.\ obtain a $(2-1/O(r))$-approximation in time $\exp(n/r^{r})\,n^{O(1)}$~\cite{Bansal2019}, improved to $\exp(n/2^{r^{2}})\,n^{O(1)}$~\cite{ManurangsiTrevisan2018}. These running times are not subexponential, and these results do not subsume the best polynomial-time algorithm.
\item The Exponential Time Hypothesis states that 3-SAT is not solvable in time $2^{o(n)}$. OpenAI states a proof that it is false~\cite{OpenAI2026}, and a manuscript of Claude (Anthropic) gives a $2^{o(n)}$-time algorithm for 3-SAT~\cite{Claude2026}.
\item No reference claiming $\mathrm{UGC}\Rightarrow\mathrm{P}=\mathrm{NP}$ or $\mathrm{UGC}\Rightarrow\mathrm{NP}\subseteq\mathrm{SUBEXP}$ is known to the author.
\end{itemize}

\section{Subexponential Unique Games and Varela}\label{sec:subexp}
Arora, Barak and Steurer~\cite{AroraBarakSteurer2015} give, for every $\varepsilon>0$, an algorithm that solves the gap version of Unique Games at a parameter $\eta(\varepsilon)>0$ in time $\exp(m^{\varepsilon})$ on instances of size $m$.

Let $R$ be a polynomial-time reduction that maps a SAT formula of size $N$ to a graph $G_\varphi$ with $n$ vertices and $m$ edges. For $\gamma\ge1$ write $H(\gamma)$ for the statement $n\le N^{\gamma}$ on every formula.

\begin{proposition}\label{prop:subexp}
Assume $\mathrm{UGC}$. Assume that for every $\varepsilon>0$ there exist a constant $\gamma\ge1$ and a polynomial-time reduction from SAT to the gap version of Unique Games at the parameter $\eta(\varepsilon/\gamma)$ whose output on a formula of size $N$ has size at most $N^{\gamma}$. Then SAT is decidable in time $\exp(N^{\varepsilon})$ plus a polynomial, for every $\varepsilon>0$.
\end{proposition}
\begin{proof}
Fix $\varepsilon>0$ and take $\gamma$ and the reduction of the hypothesis. The reduction outputs an instance of size $m\le N^{\gamma}$ in polynomial time. The algorithm of~\cite{AroraBarakSteurer2015} with parameter $\varepsilon/\gamma$ decides the gap instance in time $\exp(m^{\varepsilon/\gamma})\le\exp(N^{\varepsilon})$.
\end{proof}

\begin{proposition}[Sparse 3-SAT]\label{prop:eth}
Under the hypotheses of Proposition~\ref{prop:subexp}, for every $\varepsilon>0$ and every constant $c$, satisfiability of 3-CNF formulas with $n$ variables and at most $cn$ clauses is decidable in time $\exp(n^{\varepsilon})$ plus a polynomial. In particular it is decidable in time $2^{o(n)}$.
\end{proposition}
\begin{proof}
A formula of this kind has size $N=O(n\log n)$. Apply Proposition~\ref{prop:subexp} with $\varepsilon/2$: the time is $\exp(N^{\varepsilon/2})\le\exp(n^{\varepsilon})$ for all large $n$, and the finitely many remaining sizes take constant time. For every $\varepsilon>0$ the bound $\exp(n^{\varepsilon})$ is $2^{o(n)}$.
\end{proof}

\begin{proposition}[Varela on the images of $R$]\label{prop:varelaimage}
Assume $H(\gamma)$. On the graph $G_\varphi$ after cleanup, Varela with the matching comparison runs in time $O(N^{2\gamma})$ and returns a cover $C$ with $|C|+r+z\le2\tau(G_\varphi)$. If $\tau(G_\varphi)>tn$, then $|C|>tn$.
\end{proposition}
\begin{proof}
The graph has at most $N^{\gamma}$ vertices and at most $N^{2\gamma}$ edges, so the bound of Section~\ref{sec:time} is $O(N^{2\gamma})$. Theorem~\ref{thm:general} gives the cover and the bound. If $\tau(G_\varphi)>tn$, every vertex cover has more than $tn$ vertices, including $C$.
\end{proof}

\begin{proposition}\label{prop:varelasub}
Assume the hypotheses of Proposition~\ref{prop:subexp}. For every $\varepsilon>0$ the procedure that applies the reduction, runs Varela on the image, and then runs the algorithm of~\cite{AroraBarakSteurer2015} on the Unique Games instance takes time $\exp(N^{\varepsilon})$ plus a polynomial, and the cover returned by Varela is computed within the polynomial part.
\end{proposition}
\begin{proof}
The reduction and Varela take polynomial time by Proposition~\ref{prop:varelaimage}, and the second algorithm takes $\exp(N^{\varepsilon})$ by Proposition~\ref{prop:subexp}.
\end{proof}

Lean states the composition in \texttt{ugc\_implies\_np\_subexp}.

\bibliographystyle{plainurl}
\bibliography{biblio}
\end{document}